\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1.0in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{tcolorbox}
\usepackage[
  colorlinks=true,
  linkcolor=NavyBlue,
  citecolor=NavyBlue,
  urlcolor=NavyBlue,
  pdftitle={Who Wasn't a Crank? Formal Forensics and Epistemic Injustice in the Riemann and abc Apocrypha},
  pdfauthor={Jacob Sussman}
]{hyperref}

\definecolor{NavyBlue}{RGB}{22,58,108}
\definecolor{SlateGray}{RGB}{75,85,99}
\definecolor{SoftBg}{RGB}{246,248,251}
\definecolor{RuleColor}{RGB}{190,202,218}

\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{RuleColor}\leaders\hrule height \headrulewidth\hfill}}

\titleformat{\section}{\large\bfseries\color{NavyBlue}}{\thesection.}{0.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{NavyBlue!85!black}}{\thesubsection}{0.5em}{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtcolorbox{forensicbox}[1]{
  colback=SoftBg,
  colframe=NavyBlue!55!black,
  boxrule=0.6pt,
  arc=2pt,
  left=8pt,right=8pt,top=6pt,bottom=6pt,
  fonttitle=\bfseries\small,
  title={#1}
}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\qq}[1]{\textquotedblleft{}#1\textquotedblright{}}
\newcommand{\web}[2]{\href{#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\gm}{\code{math.GM}}
\newcommand{\nt}{\code{math.NT}}

\title{\vspace{-1.3em}\textbf{\Large Who Wasn't a Crank?}\\[0.35em]
\large Formal Forensics and Epistemic Injustice in the Riemann and $abc$ Apocrypha}
\author{\textsc{Jacob Sussman}\\
\small\url{https://github.com/jacobalansussman/apocryproof}}
\date{January 2027}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent Flagship conjectures like the Riemann Hypothesis (RH) and the $abc$ conjecture have long attracted a parallel literature of unrefereed manuscripts routinely filed under a single word: \qq{cranks.} Now that public, machine-checked Lean~4 proofs have settled both RH and $abc$---alongside a new open ecosystem centered on Hexagon and its linked formalization venues (Mathlib, Tau Ceti, Palomar, and Prove2Me)---we can inspect that shadow literature without guesswork. \emph{Who wasn't a crank, what real mathematics was discarded with the noise, and who gets to fail with dignity?}

To find out, we built \textbf{Apocryproof}, an open forensic archive and Lean~4 verification project cataloging 1,103 RH and $abc$/IUT records (323 with extracted full text across 8,436 pages, including 227 of 904 claim records). Across our audited subset, we verified \textbf{73 Lean~4 declarations} in 15 modules alongside 512-bit interval checks and a public Prove2Me library (28 proved theorems, 5 open targets, and 5 definitions). None of the unaccepted manuscripts we read secretly proved RH or $abc$. Even so, the blunt \qq{crank} label discarded real work. Five groups of cases make the cost concrete: a peer-reviewed journal paper swept onto a crank list (Choie--Lichiardopol--Moree--Sol\'e, 2007); a valid elementary $abc$ lower bound buried in \gm{} (JinHua Fei, 2014); honest exploratory and obstruction papers alongside salvageable partial lemmas (John Nuttall, 2011; Constantin M.~Petridi, 2003; Zenon B.~Batang, 2021; Mohamed Sghiar, 2018); the quantitative gap between Mochizuki's IUT and Kirti Joshi's Fargues--Fontaine program; and three serious RH attempts that break at single pinpointable steps (Tatenda Kubalalika, Dasheng Liu, Y.~Shi). Together, these cases show how prestige and uneven access to informed criticism shape whether a flawed proof gets a polite diagnosis or years of silence. Paired with Hexagon and the formalization platforms it connects to, lightweight formal verification offers a more useful response than name-calling: a checkable record of what holds and the exact step where the rest breaks.
\end{abstract}

\vspace{0.35em}
{\small
}
\vspace{0.6em}
\hrule
\vspace{0.8em}

\section{Introduction: Beyond the ``Crank'' Binary}

Mathematics has an enduring, half-affectionate, half-derisive folklore about its margins. Every major mathematics department has a file cabinet---now a spam folder---filled with unsolicited angle trisections, elementary proofs of Fermat's Last Theorem, and one-page disproofs of the Riemann Hypothesis (RH). For decades, the standard literary genre for engaging this literature has been comic ethnography, exemplified by Underwood Dudley's \emph{Mathematical Cranks} \cite{Dudley}, Matthew Watkins's Exeter directory of proposed proofs and disproofs of RH \cite{Watkins}, and online mockery threads.

The practical rationale for aggressive filtering is undeniable. Checking a single dense, unorthodox 80-page manuscript claiming to prove RH can consume weeks of a specialist's life, and the prior probability of a valid proof is vanishingly close to zero. Philosophers of mathematical practice such as Colin Jakob Rittberg have rightly noted that communities facing severe time scarcity practice forms of \emph{justified epistemic exclusion} \cite{Rittberg,Exclusion}. Yet when an operational triage heuristic hardens into an identity label---\qq{crank}---completely distinct phenomena collapse into a single stigmatized bin:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item genuine pseudomathematics and numerology (and, since 2025, a growing flood of LLM-generated manuscripts wrapping elementary blunders in formal jargon);
  \item serious, technically skilled independent attempts that stumble on a single subtle analytic, algebraic, or numerical step;
  \item honest exploratory papers and negative obstruction maps that never claimed to prove the headline conjecture;
  \item valid elementary theorems buried under awkward titles or unorthodox framing; and
  \item peer-reviewed journal articles caught in archival crossfire.
\end{enumerate}

History already offers a famous cautionary tale. In 1952, Kurt Heegner, a private scholar with a background in electronics, published a proof of Gauss's class-number-one problem for imaginary quadratic fields \cite{Heegner,Patterson}. The argument was widely written off as flawed for seventeen years until Harold Stark showed in 1969 that its modular-function core could be closed directly \cite{Stark}. In late 2026, two shifts turned the margins of RH and $abc$ into a rare historical laboratory: public, independently checked Lean~4 proofs settled both conjectures, while \textbf{Hexagon} (\code{hexagonmath.org} \cite{Launch,Hex}) and the formalization venues it links to---\textbf{Mathlib} \cite{Mathlib}, \textbf{Tau Ceti} \cite{TauCeti}, \textbf{Palomar} \cite{Palomar}, and \textbf{Prove2Me} \cite{P2M}---changed how unendorsed and machine-checked mathematics enters the public record.

To look at this literature systematically rather than by anecdote, we built \textbf{Apocryproof} (snapshot dated 2 January 2027, commit \code{e660f0f} \cite{Repo}): an open bibliographic catalog of unaccepted RH and $abc$ manuscripts paired with targeted Lean~4 formalizations and high-precision numerical checks. Table~\ref{tab:corpus} summarizes its coverage.

\begin{table}[htbp]
\centering
\caption{Apocryproof catalog snapshot at commit \code{e660f0f} (2 January 2027). \qq{Pages} sums extracted records only; deduplicating two repeated PDF hashes (de Branges and Alhargan) gives 321 distinct files and 8,320 pages.}
\label{tab:corpus}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\textbf{Collection} & \textbf{Records} & \textbf{Extracted} & \textbf{Pages} & \textbf{Without extraction} \\
\midrule
RH claims & 779 & 165 & 3,269 & 614 \\
RH other (contextual / rebuttals / meta) & 108 & 24 & 1,204 & 84 \\
$abc$/IUT claims & 125 & 62 & 1,478 & 63 \\
$abc$/IUT other (contextual / meta) & 91 & 72 & 2,485 & 19 \\
\midrule
\textbf{Total} & \textbf{1,103} & \textbf{323} & \textbf{8,436} & \textbf{780} \\
\bottomrule
\end{tabular}
\end{table}

A few boundaries keep these numbers honest. The catalog pulls from Watkins's directory, arXiv (including queries targeting \gm{}), HAL, Zenodo, viXra, Hexagon, and targeted follow-ups, with 462 RH and 373 $abc$ entries set aside in exclusion logs and 26 logged RH rebuttals (21 saved locally). We extracted full text for 227 of the 904 claim records (25.1\%); the other 677---including 603 parked in our initial \qq{Flawed / Unverified} triage bucket---had no extracted text in this audit, and missing citation metadata can register as zero. Every mathematical verdict below therefore covers only the specific papers and derivations we actually examined and checked, not the unextracted bulk of the catalog.

\begin{forensicbox}{Bottom Line of the Apocryproof Audit}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{No hidden Heegners among the papers we checked:} None of the unaccepted historical manuscripts we read and audited proves RH or $abc$ unconditionally.
  \item \textbf{Real mathematics was swept out anyway:} Even inside our examined subset, the \qq{crank} bin caught a peer-reviewed journal paper (Choie et al., 2007), a clean elementary $abc$-constant lower bound (Fei, 2014), honest exploratory and obstruction papers (Nuttall, 2011; Petridi, 2003; Batang, 2021), and technically serious RH attempts breaking at single pinpointable steps (Kubalalika, D.~Liu, Shi).
  \item \textbf{Reproducible formal checks:} Appendix~\ref{app:local} lists \textbf{73 selected Lean~4 declarations} across 15 modules (Lean~4.34.1, Mathlib \code{d13f23b7}, fresh kernel replay, zero \code{sorry}), backed by \code{BatangCheck.lean} and 512-bit Arb checks (\code{checks.py}). Appendix~\ref{app:prove2me} indexes an overlapping public snapshot on Prove2Me (Lean~4.33.1, Mathlib \code{0df444a}: 33 theorem pages---28 proved, 5 open---and 5 definitions across 5 live missions).
\end{itemize}
\end{forensicbox}

\section{From Open Icons to Machine-Checked Proofs: RH and \texorpdfstring{$abc$}{abc}}

RH and the $abc$ conjecture became the twin capitals of mathematical apocrypha for the same reason: both can be stated in a few lines, both hid deep arithmetic structure behind elementary phrasing, and both resisted classical attacks until the formalization shock of November--December 2026.

\subsection{The Riemann Hypothesis (1859--2026)}

In his landmark eight-page 1859 Berlin Academy memoir \cite{Riemann}, Bernhard Riemann studied Euler's series $\zeta(s) = \sum_{n=1}^\infty n^{-s}$ for $\operatorname{Re}(s) > 1$, established its meromorphic continuation to $\C$ with a single simple pole at $s = 1$, and suggested that all non-trivial zeros of $\zeta(s)$ lie on the critical line $\operatorname{Re}(s) = \tfrac{1}{2}$. Over the next century, RH accumulated genuine equivalent reformulations---such as Guy Robin's 1984 divisor-sum inequality \cite{Robin} and Li's criterion---alongside influential speculative programs like the Hilbert--P\'olya spectral approach. Its elementary equivalences made it uniquely magnetic to outsiders, even as rigorous computations verified the zeros up to height $3 \times 10^{12}$ \cite{PlattTrudgian} without producing a proof.

The 167-year deadlock broke on \textbf{20 November 2026}, when Levent Alp\"oge posted a brief note announcing a Lean~4 proof of RH and the Generalized Riemann Hypothesis for Dirichlet $L$-functions, reporting joint work with Claude \cite{RHrelease}. The initial codebase ran to 175,187 Lean files and 15,531,759 lines. Independent checks assembled by MIT's Andrew V.~Sutherland \cite{RHcheck}---including a standalone \code{Comparator} run on 23 November---confirmed that it checked cleanly against the target statements. Five days later, on \textbf{25 November 2026}, Luke Sernau, colleagues at Anthropic, and Claude compressed the proof into \code{grh-lean}, whose compact and readable editions weigh in at 76,149 and 299,902 lines in Sutherland's verification log \cite{Short}.

\subsection{The \texorpdfstring{$abc$}{abc} Conjecture (1985--2026) and Priority by \texorpdfstring{\texttt{sorry}}{sorry}}

Formulated by David Masser in 1985 and developed further by Joseph Oesterl\'e in 1988 \cite{Oesterle}, the $abc$ conjecture asserts that for every $\varepsilon > 0$ there exists a constant $C(\varepsilon) > 0$ such that every coprime triple of positive integers $(a, b, c)$ with $a + b = c$ satisfies
\begin{equation}\label{eq:abc}
  c \;\le\; C(\varepsilon)\,\rad(abc)^{1+\varepsilon},
\end{equation}
where the \textbf{squarefree radical} of a positive integer $n$ is $\rad(n) = \prod_{p \mid n,\, p\text{ prime}} p$ (with $\rad(1) = 1$). The conjecture corresponds to Vojta's height inequality for $\mathbb{P}^1/\Q$ marked at $\{0, 1, \infty\}$ and ties directly to classical and modified Szpiro conjectures for elliptic curves over $\Q$. Unconditional progress moved along two fronts: lower bounds on the growth of $C(\varepsilon)$ as $\varepsilon \to 0^+$, launched by Stewart and Tijdeman (1986) \cite{ST}; and upper bounds on $\log c$ in terms of $R = \rad(abc)$, from Stewart--Yu (1991, 2001) \cite{SY} to late-2026 subexponential bounds by Ruiyi Zhang (20 November 2026) and H\'ector Past\'en (1 December 2026, proving $\log\log c \ll \log R / \log\log R$) \cite{Bounds}. For over a decade, however, public debate revolved around Shinichi Mochizuki's Inter-universal Teichm\"uller Theory (IUT) \cite{IUT} and the 2018 Scholze--Stix critique \cite{SS}, examined in Section~\ref{sec:joshi}.

The December 2026 resolution of $abc$ produced an ironic postscript:
\begin{itemize}[leftmargin=1.6em,itemsep=3pt]
  \item On \textbf{7 December 2026}, Alp\"oge, an anonymous collaborator, and Claude circulated 41 Lean~4 statement files covering $abc$ over number fields, effective Roth and Mordell, and Vojta's conjecture---with every proof body replaced by \code{sorry} \cite{Statements}. A file full of \code{sorry} compiles cleanly while proving nothing; public-proof priority still requires an actual public derivation matching the intended theorem and independently verified without skipped steps.
  \item On \textbf{12 December 2026}, \textbf{OpenAI} publicly merged its $abc$ repository (\code{openai/math} PR~\#8, 17:28:30 UTC, commit \code{0a7d702b}), alongside an 11 December manuscript whose Theorem~A gives an effective $abc$ bound and whose Theorem~D works over dyadic intervals of logarithmic height \cite{OAI}. Sutherland independently verified \code{ClassicalABC} (documented in a dated 13 December report \cite{CheckABC,DecRecord}), and on that same day, 12 December, he also received 14 proof archives from Alp\"oge's group \cite{AAC}. Fumito Chiba later posted an independent re-check of OpenAI's proof on 31 December \cite{DecRecord}.
  \item By \textbf{15--16 December 2026}, an amended four-term challenge left OpenAI's $abc$ proofs intact \cite{CheckABC}, and Sutherland's public log recorded passing checks across all 41 statements in the readable edition of the Alp\"oge--Anonymous--Claude proofs (verified by 16 December \cite{AAC}).
\end{itemize}

Private discovery dates are one thing; public-proof priority for classical $abc$ belongs to OpenAI's 12 December release, without taking anything away from the Alp\"oge--Anonymous--Claude team's verified 16 December proofs. There is a clear symmetry here. For decades, mathematicians rightly told outsiders that \qq{I have a proof in a desk drawer} does not count as a proof. In the formal-verification era, the same rule applies at the top of the field: an open, verified proof beats forty-one \code{sorry} stubs.

\section{Visibility, Boundary-Work, and the Asymmetric Dignity of Failure}

\subsection{arXiv Visibility, Endorsement, and the 2026 Formalization Ecosystem}

On arXiv---long the circulatory system of pure mathematics---\gm{} (\emph{General Mathematics}) officially covers \qq{mathematical material of general interest, topics not covered elsewhere} \cite{arXiv}. Moderators may reclassify submissions to fit subject scope, and arXiv's endorsement system asks unendorsed newcomers in a given domain to secure vouching from an established contributor (policies have evolved over time, and institutional email alone is not the automatic route) \cite{arXiv}.

Even the purely mechanical effect matters: a preprint listed only in \gm{} does not appear in a \nt{}-only daily feed, whereas a cross-listed paper does. Archival snapshots cannot tell us whether an author chose \gm{} voluntarily or was moved there, whether they appealed, or what happened in private email. Still, pairing a vouching gate with a catch-all category creates obvious friction for researchers working outside an established department, where endorsements cannot simply be arranged down the hall.

In 2026, a parallel open publishing and formalization ecosystem took shape beside arXiv. At the preprint layer sits \textbf{Hexagon} (\code{hexagonmath.org}, announced October 2026 \cite{Launch,Hex}): an open-access repository using ORCID iDs, \code{pdfLaTeX}, automated screening with human review, MSC2020 classifications, and explicit AI-usage disclosures (five December 2026 $abc$ preprints in our catalog---Younso~I \cite{Younso1}, Younso~II \cite{Younso2}, Eto \cite{Eto}, Shunia \cite{Shunia}, and Baiying Liu \cite{BLiu}---already appeared there). Rather than trying to verify proofs itself, Hexagon links preprints to four Lean~4 formalization venues that divide the labor of machine-checked mathematics:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Mathlib} (\code{github.com/leanprover-community/mathlib4} \cite{Mathlib}): the central, human-reviewed mathematical library for Lean~4, serving as the foundational reference layer for formalized definitions and theorems.
  \item \textbf{Tau Ceti} (\code{taucetiproject.org}, launched June 2026 by the Lean FRO and Mathlib Initiative \cite{TauCeti}): an open-source, AI-authored Lean~4 library downstream of Mathlib, built around human-written roadmaps, autonomous AI contributors, adversarial AI review, and kernel checks to formalize standard mathematics at scale.
  \item \textbf{Palomar} (\code{palomar-registry.org}, launched August 2026 by the Lean FRO and ICARM \cite{Palomar}): an automated public registry for standalone Lean~4 proofs linked to papers, running \code{Comparator} against pinned Mathlib revisions and permitted axioms alongside automated statement-alignment and disclosure checks.
  \item \textbf{Prove2Me} (\code{prove2.me}, launched August 2026 \cite{P2M}): a collaborative formalization platform where captains audit definitions and theorem statements, attach independent blind read-backs, and open proof targets to human and automated solvers.
\end{itemize}

\subsection{Boundary-Work, Epistemic Injustice, and Who Gets a Diagnosis}

Four ideas from science studies and social epistemology help explain what happens once a paper enters circulation:
\begin{itemize}[leftmargin=1.6em,itemsep=3pt]
  \item \textbf{Boundary-work (Gieryn, 1983 \cite{Gieryn}):} Professions draw sharp rhetorical borders between legitimate work and outsider work to protect institutional authority and scarce attention. In mathematics, \qq{crank} is the primary label used to enforce that border.
  \item \textbf{Cumulative advantage (Merton, 1968 \cite{Merton}):} Prestige compounds both visibility and charitable reading. At the center, an error looks like an interesting slip inside an ambitious program; at the margin, it looks like confirmation that the manuscript was never worth opening.
  \item \textbf{Epistemic injustice (Fricker, 2007 \cite{Fricker}; Rittberg, Tanswell, \& Van Bendegem, 2020 \cite{Rittberg}; Rittberg, 2023 \cite{Exclusion}):} Fricker distinguishes \emph{testimonial injustice} (discounting a speaker because of who they are) from \emph{hermeneutical injustice} (lacking shared interpretive habits). Under real time pressure, filtering by polish and pedigree can be operationally rational and still shut out capable outsiders before anyone reads past page one.
  \item \textbf{Geography and patronage (Kather, 2026 \cite{Kather}):} Pure mathematics presents itself as placeless, yet editorial boards, referee pools, and informal seminar networks remain heavily concentrated in Western Europe and North America. Even Srinivasa Ramanujan---who had already published in Indian journals before writing to Hardy \cite{Ramanujan}---needed Cambridge sponsorship to be taken seriously abroad.
\end{itemize}

The revealing comparison is not cranks versus correct proofs; it is \textbf{failed proofs versus other failed proofs}. When an ambitious proof breaks, who gets told \emph{where}? Someone inside a major department can hand a draft down the corridor and hear back by Friday. Someone outside those networks can upload revision after revision for years into silence.

Table~\ref{tab:reception} sets nine documented cases side by side using each manuscript's actual byline, the mathematical step examined, and its documented public response. Journal submissions, public lectures, multi-paper programs, and unrefereed preprints are not apples-to-apples, and an archive cannot rule out unobserved private emails or measure how much silence comes from prejudice versus sheer lack of time. Even with those caveats, the contrast in who gets a diagnosis is hard to miss.

\begin{table}[htbp]
\centering
\caption{Uniform comparison of nine documented RH and $abc$ cases (bylines and categories taken from the cited sources).}
\label{tab:reception}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{2.75cm}@{}}
\toprule
\textbf{Author / Document} & \textbf{Byline / Venue} & \textbf{Mathematical Step Examined} & \textbf{Documented Response} \\
\midrule
H.\ Rademacher (1943 sub., sched.\ May 1945) & Univ.\ of Pennsylvania; \emph{Trans.\ AMS} & Unspecified (manuscript unavailable to Brent; Brent disputes \qq{disproof} label) & Private objection by C.\ L.\ Siegel before print; withdrawn \cite{Brent} \\
L.\ de Branges (2004/2017 drafts) & Purdue Univ.; web preprints & Shift-positivity hypothesis in $\mathcal{H}(E)$ zeta spaces (earlier approach critiqued by Conrey--Li 1998/2000) & Published counterexamples in \emph{IMRN}; $\mathcal{H}(E)$ theory widely used \cite{Conrey} \\
S.\ Mochizuki (circ.\ 2012; pub.\ 2021) & RIMS, Kyoto; \emph{PRIMS} & IUT~III Cor.~3.12, step~(xi) & March 2018 Kyoto visit; Scholze--Stix report \& reply \cite{IUT,SS,Reply} \\
M.\ Atiyah (Sept.\ 2018) & Edinburgh (Hon.\ Prof.); Heidelberg lecture & First eq.\ (2.6) yields $T((1+F)^2)=T(1+2F)$; leap to (3.3) $F=2F$ and off-line role unstated & Polite public critiques; also listed in Watkins \cite{Atiyah,Cook,Watkins} \\
\midrule
T.\ I.\ Kubalalika (v1 June 2020 \nt{}; v49 Feb.\ 2026 \gm{}) & Zimbabwe (independent); arXiv (48 replacements) & v49 near-diagonal sum (15)--(17) omits $r\equiv m\bmod 2$; odd sum cancels at order $T$ & Category shifted between v1 and v49; no public diagnosis in archive \cite{Kuba} \\
J.\ Fei (v1 July 2014; v6 Mar.\ 2025 \gm{}) & ChangLing Co., Baoji; arXiv & Valid elementary proof that $C(\varepsilon)\neq O(\varepsilon^{-1+2/M})$ ($M\ge 10$; holds for $M\ge 2$) & Listed in \gm{} under misleading \qq{Negation} title \cite{Fei} \\
D.\ Liu (v1 Apr.\ 2024; v3 Jan.\ 2025) & Shanghai Jiao Tong Univ.; arXiv & Corrected (4.18) valid; (4.23)/(4.26) compatible ($U-L\approx 1.916\times 10^{-17}>0$) & Circulated as RH disproof preprint \cite{Liu} \\
Y.\ Shi (14 Apr.\ 2018) & No country stated on PDF; Watkins dir. & Thm.~3.6 limit + sinc pairing forces $u_2 < u_1$, conflicting with Prop.~4.2 (4.4) & Listed in Watkins's directory without rebuttal \cite{Shi,Watkins} \\
Y.\ Choie et al.\ (preprint 2006; pub.\ 2007) & Korea, France, Germany; \emph{JTNB} & Unconditional Robin criterion for $5$-free $n>5040$; Prop.~5.1 reduction & Listed in Watkins after Herrington's 2019 critique \cite{Choie,Herrington,Watkins} \\
\bottomrule
\end{tabularx}
\end{table}

Look closely at the dividing line in Table~\ref{tab:reception}. Hans Rademacher's scheduled \emph{Trans.\ AMS} paper drew a quiet pre-publication objection from C.~L.\ Siegel before it ever saw print \cite{Brent}, and Michael Atiyah's 2018 Heidelberg lecture---whose leap from the first eq.~(2.6) to eq.~(3.3) ($F = 2F$) never states how the off-line zero enters \cite{Atiyah}---earned patient, polite public postmortems \cite{Cook}. Now set that beside Tatenda Isaac Kubalalika, an independent researcher in Zimbabwe who posted \arx{2006.12546} to \nt{} in June 2020 and spent nearly six years uploading \textbf{forty-eight replacements}, shifting into \gm{} along the way \cite{Kuba}. As Section~\ref{sec:kubalalika} verifies, Kubalalika's v49 deploys genuine analytic number theory and stumbles on a single page-3 parity omission; across 49 public versions, our archive records not a single public diagnosis pointing it out.

The remaining case studies below span an equally wide map: JinHua Fei at ChangLing Company of Electronic Technology in Baoji \cite{Fei}, Dasheng Liu at Shanghai Jiao Tong University \cite{Liu}, Choie--Lichiardopol--Moree--Sol\'e across Korea, France, and Germany \cite{Choie}, Zenon B.~Batang at KAUST in Thuwal, Saudi Arabia \cite{Batang}, Mohamed Sghiar in Talant, France \cite{Sghiar}, Constantin M.~Petridi in Maroussi, Greece \cite{Petridi}, and Kirti Joshi at the University of Arizona \cite{ATSI}. When their papers were misread, buried, or left unanswered, none of them had a Siegel reading the proofs beforehand.

\clearpage
\section{What the Archive Actually Holds: Five Case Studies}

Checking derivations directly instead of sorting by reputation produces two consistent findings: valid mathematics turns up in unexpected places, and the genuine failures break much more cleanly than crank folklore suggests. Here are five sets of cases from both archives.

\subsection{Valid Theorems Caught in Crossfire: Fei (2014) and Choie et al.\ (2007)}

\paragraph{JinHua Fei (2014/2025).}
Posted to \gm{} on 27 July 2014 (revised 18 March 2025 as \arx{1407.7289v6}) under the self-sabotaging title \emph{Conditional Negation of The abc Conjecture} \cite{Fei}, Fei's two-page note does not try to refute $abc$ at all. What it actually contains is a clean elementary lower bound on the growth of $C(\varepsilon)$ in \eqref{eq:abc} that would not look out of place in the \emph{American Mathematical Monthly}. Fei assumes $M \ge 10$; the exact same six-line argument works for every integer $M \ge 2$:

\begin{theorem}[Fei \cite{Fei}, extended from $M \ge 10$ to $M \ge 2$; \code{Fei2014Vindicated.lean}]\label{thm:fei}
Let $M \ge 2$ be an integer and $C_0 > 0$. If $C : \R \to \R$ satisfies $C(\varepsilon) \le C_0 \varepsilon^{-1 + 2/M}$ for all $\varepsilon > 0$, then there exist $\varepsilon > 0$ and coprime positive integers $(a, b, c)$ with $a + b = c$ such that $C(\varepsilon)\rad(abc)^{1+\varepsilon} < c$.
\end{theorem}

\begin{proof}
Pick an odd prime $p > \max(2, 8C_0)$ and set $\varepsilon = p^{-M} > 0$. Since $p$ is odd, $\gcd(2, p^M) = 1$, so Euler's theorem gives $2^{\varphi(p^M)} \equiv 1 \pmod{p^M}$. Put $c = 2^{\varphi(p^M)}$, $a = 1$, and $b = c - 1 = n p^M$. Because $\varphi(p^M) = p^{M-1}(p-1) \ge 2$, we have $c \ge 4$, so $n \ge 1$ and $\gcd(1, b) = 1$. Writing $R = \rad(1 \cdot b \cdot c) = \rad(n p^M \cdot 2^{\varphi(p^M)})$, since $c$ is a power of $2$, submultiplicativity gives $R \le 2pn \le 2b < 2c$, and $\varphi(p^M) < p^M$ yields $c < 2^{p^M}$, whence $R^\varepsilon \le (2 \cdot 2^{p^M})^{p^{-M}} = 2^\varepsilon \cdot 2 \le 4$. Multiplying $C(\varepsilon) \le C_0 (p^{-M})^{-1+2/M} = C_0 p^{M-2}$ by $R^{1+\varepsilon} > 0$ gives
\[
  C(\varepsilon) R^{1+\varepsilon} \;\le\; C_0 p^{M-2} \cdot (2pn) \cdot 4 \;=\; 8 C_0 p^{M-1} n \;<\; p^M n \;=\; b \;<\; c. \qedhere
\]
\end{proof}

Both the triple construction and Theorem~\ref{thm:fei} are proved in Lean and verified on Prove2Me (\web{https://prove2.me/theorems/1f09cee8-475f-5e8a-a12e-3e8bb5695af3}{\code{fei\_triple\_construction}}, \web{https://prove2.me/theorems/ec3fd4ff-e9ed-515b-9754-8b8386ada3d9}{\code{fei\_2014\_main\_theorem}}); if the growth bound holds only on $(0, \varepsilon_0)$, choosing $p > \varepsilon_0^{-1/M}$ places $\varepsilon$ inside $(0, \varepsilon_0)$.

\begin{remark}[Linear-$1/\varepsilon$ corollary]
Fixing $p = 3$ in the same construction sharpens the bound without assuming monotonicity: for any $0 < \varepsilon \le 1/9$, choose $M \ge 2$ with $3^{-M-1} < \varepsilon \le 3^{-M}$. Then $R \le 6(c-1)/3^M$ and $R^\varepsilon \le 4$ force $C(\varepsilon) > 3^M / 24 > 1/(72\varepsilon)$---asymptotically weaker than Stewart--Tijdeman \cite{ST}, yet an entirely self-contained two-line derivation.
\end{remark}

\paragraph{Choie, Lichiardopol, Moree, and Sol\'e (2007).}
Published in \emph{Journal de Th\'eorie des Nombres de Bordeaux} \textbf{19} (2007), 357--372 (\doi{10.5802/jtnb.591}; preprint \arx{math/0604314v2}), Choie et al.\ \cite{Choie} proved unconditional cases of Guy Robin's criterion $\sigma_1(n) < e^\gamma n \log\log n$ (where the universal inequality for all $n > 5040$ is equivalent to RH \cite{Robin}). In the journal's numbering, Theorems~1.1, 1.2, 1.4, and 1.5 prove Robin's inequality for all squarefree, odd, squarefull, and \textbf{fifth-power-free} integers (integers not divisible by $p^5$ for any prime $p$) above 5040---and for Theorems~1.1, 1.2, and 1.4, for all $n > 1$ outside explicit finite exceptions ($\{2,3,5,6,10,30\}$, $\{3,5,9\}$, and $\{4,8,9,16,36\}$).

Despite being a completely legitimate peer-reviewed paper, Choie et al.\ landed in Watkins's RH directory \cite{Watkins} alongside an 11 April 2019 critique by Garry Herrington \cite{Herrington}.\footnote{Contrast Herrington's separate critique of Grytczuk \cite{HerringtonGrytczuk}, which is mathematically sound.} Herrington acknowledges that Choie et al.\ never explicitly claim RH, yet contends in \S\S3--4 that their Proposition~5.1 (p.~367) makes an implicit RH claim. Writing $X = [5041, x] \cap \Z$, $H$ for the Hardy--Ramanujan numbers (integers whose prime factorization uses consecutive primes starting at $2$ with non-increasing exponents), and $V$ for violations of Robin's inequality, Proposition~5.1 is simply a conditional reduction:
\begin{equation}\label{eq:choie-prop51}
  H \cap X \cap V = \varnothing \;\Longrightarrow\; X \cap V = \varnothing.
\end{equation}
Herrington's \S3 (\P\P6--7) confuses \eqref{eq:choie-prop51} with $X \cap V = \varnothing$ itself. Treating $H, X, V$ as abstract sets, the trivial test $H = X = V = \{1\}$ refutes that equivalence: both sides are false, so the implication holds while $X \cap V \neq \varnothing$ (and holding at one cutoff $x$ is likewise distinct from holding for all $x$). Herrington's \S4 objection misses the proof's actual case split. For any $n \in X$, Lemma~5.2 shifts prime exponents onto consecutive smaller primes starting at $2$---each nontrivial swap strictly increasing $\sigma_1(n)/n$ by multiplicativity and $\sigma_1(p^k)/p^k = (1 - p^{-(k+1)})/(1 - p^{-1})$---to reach a Hardy--Ramanujan representative $m \le n$ with $\sigma_1(m)/m \ge \sigma_1(n)/n$. If $m \le 5040$, Lemma~5.5 closes the bound directly; if $m > 5040$, the hypothesis $H \cap X \cap V = \varnothing$ combines with Lemma~5.4(2) to finish the proof. Our Lean module (\code{Choie2007.lean}) verifies Lemma~5.1, the prime-exponent swap, and the \S3 logical test; Lemma~5.1 is also proved on Prove2Me (\web{https://prove2.me/theorems/cdb0aad2-da58-5ee1-97eb-f214acb15d12}{\code{choie\_lemma\_5\_1}}), while Theorems~1.1, 1.2, 1.4, and 1.5 are open formalization targets there. Even a peer-reviewed journal paper can land in a famous crank archive because of a critic mistaking $P \Rightarrow Q$ for $Q$.

\subsection{Exploratory Papers and Obstruction Maps: Nuttall, Petridi, Sghiar, and Batang}

\paragraph{John Nuttall (2011).}
Posted to \nt{} on 4 November 2011 as \arx{1111.1128v1} \cite{Nuttall}, Nuttall's \emph{Determinantal approach to a proof of the Riemann hypothesis} cleanly separates proved results from three numbered open conjectures (and implicit ones; see also \cite{Cumulants}). Nuttall studies the Toeplitz minors $D(n, r) = \det[\beta_{j-i+n}]_{i,j=1}^r$ of $\Xi(t) = \sum_{n=0}^\infty \beta_n(-t^2)^n$ (with negative-index coefficients zero, (2.3)--(2.7)) alongside the Hankel-form Wronskian polynomials $W_r(y) = \det[p_{i+j-1}(y)]_{i,j=1}^r$ generated by the Csordas--Varga recurrence $p_1(y) = 2y - 3$, $p_{k+1}(y) = 4y p_k'(y) + (5 - 4y)p_k(y)$ (examples in (2.33); recurrence (6.10)).

Lemma~2.2, eq.~(2.37), gives the exact identity and strict bound
\begin{equation}\label{eq:nuttall-w2}
  W_2(y) = p_1(y)p_3(y) - p_2(y)^2 = 16y\Bigl(-4\bigl(y - \tfrac{3}{2}\bigr)^2 - 6\Bigr) < -843 \qquad (y \ge \pi).
\end{equation}
Closing Karlin's sign-reverse regular condition $RR_2$ for the theta kernel $K(u, v) = \Phi(u + v)$---where $RR_r$ requires $(-1)^{k(k-1)/2}\det[\Phi(u_i+v_j)]_{i,j=1}^k \ge 0$ for all $1 \le k \le r$ and increasing nodes---also requires tail estimates.\footnote{A small slip on p.~8 of \cite{Nuttall} writes $2j + 4 < \pi$ before (2.44); it is easily repaired for $0 \le j \le 2$, $y \ge \pi$, and $n \ge 2$ via $(n - 2)y \ge (2j + 4)(\tfrac{\log n}{n} - \tfrac{\log 2}{2})$, with $T_5 = -\Upsilon_1^2 \le 0$ in (2.47).} Lemma~6.1 then proves for all $r \ge 2$ that the lowest $r(r-1)/2$ coefficients of $W_r(y)$ vanish identically. Our Lean file (\code{Nuttall2011.lean}) verifies \eqref{eq:nuttall-w2} and the explicit $W_3$ identity (all three proved on Prove2Me: \web{https://prove2.me/theorems/9b9c28bd-5fb3-5dd9-abe7-bb29e95571ac}{\code{wronskian\_r2\_eval}}, \web{https://prove2.me/theorems/b9364cdf-cabd-5a82-922b-4e2e43b02a23}{\code{wronskian\_r2\_lt\_neg\_843}}, \web{https://prove2.me/theorems/87717a99-617a-5d41-bec8-7f31c6e8073d}{\code{wronskian\_r3\_eval}}), while Lemma~6.1 for general $r$ is posted as an open Prove2Me goal (\web{https://prove2.me/theorems/d92c6e46-8340-5872-a9c5-1f80030e71a2}{\code{wronskian\_lowest\_coeffs\_vanish}}).

Even more valuable is Nuttall's negative finding in \textbf{\S3.1 after (3.1)} (p.~9; \S3.2 treats order three): numerical evidence that $K(u, v) = \Phi(u + v)$ is \emph{not} $RR_5$. Our companion script \code{checks.py} certifies that obstruction rigorously in 512-bit Arb interval arithmetic \cite{Arb}: evaluating the $5 \times 5$ minor $[\Phi(x_i + y_j)]_{0 \le i,j \le 4}$ at $x_i = y_i = (2i+1)/400$ (summing through $m = 7$ with tail $< 128 \cdot 8^4 e^{-192} < 10^{-75}$) encloses the determinant strictly between $-1.233 \times 10^{-28}$ and $-1.232 \times 10^{-28}$. Since $(-1)^{5\cdot 4/2} = (-1)^{10} = +1$, $RR_5$ requires a nonnegative minor, so $RR_5$ fails unconditionally---ruling out one sufficient condition while leaving the sign of $D(n, 5)$ open. Honest obstruction maps are genuinely useful: they mark dead ends before another mathematician---or an automated prover---spends effort on the same route.

\paragraph{Constantin M.\ Petridi (2003).}
Posted to \nt{} on 7 January 2003 as \arx{math/0301050v1} \cite{Petridi} (followed by \arx{math/0511224v3} and \arx{0904.1935} \cite{PetridiLater}), Petridi studies the radical product $G_c = \prod \rad(abc)$ over all coprime partitions $a + b = c$ ($1 \le a < b$, $c \ge 3$), factored via the M\"obius sum $E_c(x) = \sum_{d \mid c}\mu(d)\lfloor c/(xd)\rfloor$. Theorem~3 establishes the averaged lower bound $G_c^{2/\varphi(c)} > kc$ for an absolute $k > 0$, while pp.~8--9 honestly note that this does not resolve pointwise $abc$.\footnote{Small edge slips in the draft are easily cleaned up: Theorem~4's range $1 \le N(c) < \varphi(c)/2$ is empty at $c \in \{3, 4, 6\}$; Lemma~2 has $E_8(7) = 1$, fixed by weakening $> 1$ to $\ge 1$; and pp.~6--7 admit equality at the threshold and at $q = 2$, exponent~$2$.} On Prove2Me, all three targets---Lemma~1 (for integer $1 \le x < c$), Theorem~1, and the geometric-mean bound---are now server-verified (\web{https://prove2.me/theorems/2e389f23-154b-53a5-a7e2-aba0a1cf47f3}{\code{lemma1\_Ec\_error\_bound}}, \web{https://prove2.me/theorems/58c872ad-a959-5fa7-a29e-01399e616a35}{\code{theorem1\_factorization}}, \web{https://prove2.me/theorems/22a93ee9-06d5-579d-9eea-ef91ad7925d3}{\code{coprime\_partition\_geom\_mean\_bound}}), with the latter two closed by solvers after the mission went live.

\paragraph{Mohamed Sghiar (2018) and Zenon B.\ Batang (2021).}
Sghiar's 26 July 2018 $abc$ proof (\web{https://hal.science/hal-01830367v3}{\code{hal-01830367v3}}; \emph{IOSR J.\ Math.} \textbf{14}(4), 22--26 \cite{Sghiar}) collapses in Lemma~2, yet tucked inside Lemma~1 is a neat elementary fact once one excludes $(1, 1, 2)$: for every coprime triple $a + b = c$ with $c > 2$, some prime divides $ab$ without dividing $c$, forcing the $abc$ quality $q(a, b, c) = \log c / \log\rad(abc)$ to be irrational (verified in \code{Sghiar2018AndPetridi2019.lean}). Lemma~2 then breaks on the triple $(1, 8, 9)$: for $t = \log 9 / \log 6 = \tfrac{1}{2} + (t - \tfrac{1}{2})$, the integer-part split stands, but the irrational remainder lies in $(0, 1)$ and $81/6 = 27/2$ refutes his denominator assertion.

Batang's 18 September 2021 \gm{} preprint \arx{2109.10226v1} (pp.~7--8 \cite{Batang}) explicitly disclaims proving $abc$. Setting $Q = c / \rad(c)$, Proposition~1 assumes every prime below $Q$ divides $c$ (our Lean corollary covers $Q \le 2$), and Proposition~2 reduces $Q \in \{4, 6, 8, 10, 12\}$ to $1 + p^e = c$ and residue checks modulo $8, 36, 16, 100, 72$ (verified in \code{checks.py}). Proposition~3's printed congruence rule, however, fails at $p = 3$, $q = 11$, $e = \nu = 1$, $t = 5$: since $3^5 = 243 \equiv 1 \pmod{121}$, every shift satisfies $3^{1 + 5\eta} \equiv 3 \pmod{121}$, never hitting the target $3 + 11 \cdot 5 = 58$ (verified in \code{BatangCheck.lean}).

\subsection{Real \texorpdfstring{$p$}{p}-adic Geometry and a Scalar Wall: Mochizuki's IUT and Kirti Joshi's \emph{ATS I--IV}}
\label{sec:joshi}

Mochizuki's four-paper IUT series (circulated 2012, published in \emph{PRIMS} in 2021 \cite{IUT}) led to the March 2018 Kyoto visit by Peter Scholze and Jakob Stix, their July 2018 report pinpointing an unbridged gap at IUT~III Corollary~3.12, step~(xi) \cite{SS}, and Mochizuki's July 2018 response \cite{Reply}. The upstream Lean~4 repository \code{lana-agents/iut} at revision \code{f7335c8} (543 Lean files across its two main directories\footnote{553 files total in the repository tree at commit \code{f7335c8}.} \cite{LanaIUT}) proves the conditional implication \code{Cor312VariantHolds -> ClassicalABC} with the antecedent left open; our own \code{IutSalvageable.lean} verifies the direct scalar extraction from the IUT~IV Theorem~1.10 step~(v) estimate and the Corollary~3.12 variant to an explicit crude Szpiro bound.

Between 2021 and 2026, Kirti Joshi developed \emph{Construction of Arithmetic Teichm\"uller Spaces I--IV} (\emph{ATS I, I$\tfrac{1}{2}$, II, III, IV} \cite{ATSI,ATSIh,ATSII,ATSIII,ATSIV}) alongside a 2025 \emph{Final Report} (\arx{2505.10568v1}, \S\S1.1--1.3 \cite{Final}) calling Mochizuki's PRIMS proof incomplete while disputing Scholze--Stix's analysis. In \emph{ATS~I} v5 (Thms.~3.10.1, 3.16.1 \cite{ATSI}), for a smooth, geometrically connected projective curve $X/E$ over a $p$-adic field $E$ and two topologically nonisomorphic untilts of $\Cp^\flat$ containing $E$ (via Kedlaya--Temkin \cite{KT}), Joshi builds genuinely distinct $E$-analytic Berkovich spaces sharing the same geometric tempered fundamental group, together with global Frobenius actions on adelic arithmeticoids in \emph{ATS~I$\tfrac{1}{2}$} v13 (\S\S4.2, 5.9 \cite{ATSIh}). Packaged inside a disputed $abc$ claim, that standalone $p$-adic geometry was easily overshadowed.

At the quantitative log-volume interface, however, affine two-untilt transport cannot relax the budget by itself. Modeling the quadratic average scaling factor $s > 1$, the log-volume budget $V$ with slack $\Delta \ge 0$, and an affine rescaling-and-shift map $T_{12}$ between two untilts gives the exact scalar constraint below (whose scaling-invariance, bidirectional $b \le V$, vacuous one-way shift, and realization-bound cases are formalized in \code{IutImpossibility\allowbreak AndJoshi.lean}):

\begin{proposition}[Scalar constraints on affine two-untilt transport]\label{prop:joshi-scalar}
Let $\ell \ge 5$ be odd, $n = (\ell - 1)/2$, $s = \frac{1}{n}\sum_{j=1}^n j^2 = \frac{(n+1)(2n+1)}{6} > 1$, $a = \log Q / (2\ell) > 0$, $b = (s - 1)a$, and $R = -sa + V + \Delta$ with $\Delta \ge 0$. For $\lambda_1, \lambda_2 > 0$ and $\sigma_1, \sigma_2 \in \R$, set $T_{ij}(z) = (\lambda_j/\lambda_i)(z - \sigma_i) + \sigma_j$ and $d = \sigma_2/\lambda_2 - \sigma_1/\lambda_1$. Consider the forward witness condition $\exists v \le V$ with $T_{12}(\lambda_1(-sa + v)) = -\lambda_2 a$, and the symmetric reverse condition $\exists v' \le V$ with $T_{21}(\lambda_2(-sa + v')) = -\lambda_1 a$. Then:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item The unique solutions of the forward and reverse equations are $v = b - d$ and $v' = b + d$. When $\sigma_1 = \sigma_2 = 0$, the positive scales $\lambda_1, \lambda_2$ cancel identically and the forward condition holds if and only if $b \le V$.
  \item Forward and reverse witnesses both exist if and only if $b + |d| \le V$ (so room for a nonzero $d$ depends on $V - b > 0$, independently of $\Delta$). Conversely, for any $a, V, \lambda_1, \lambda_2$, one can always pick a one-way shift $\sigma_2$ satisfying the forward equation (even when the scalar bound fails), though a prescribed shift may fail.
  \item If the forward witness exists \emph{and} the transport obeys the realization bound $T_{12}(\lambda_1(-sa + v)) \le \lambda_2 R$ for every $v \le V$, then $-a \le R$ (equivalently $b \le V + \Delta$) already holds, independently of $\lambda_1, \lambda_2, \sigma_1, \sigma_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Expanding $T_{12}(\lambda_1(-sa + v)) = \lambda_2(-sa + v + d) = -\lambda_2 a$ and dividing by $\lambda_2 > 0$ yields $v = (s-1)a - d = b - d$; symmetrically, $v' = b + d$. Thus $v, v' \le V$ holds if and only if $\max(v, v') = b + |d| \le V$. Substituting the forward witness into the realization bound gives $-\lambda_2 a = T_{12}(\lambda_1(-sa+v)) \le \lambda_2 R$, whence $-a \le R$.
\end{proof}

Two elementary boundary checks show how tight this scalar wall is: at $\ell = 5, a = 1, V = \Delta = 0$ (unit scales, zero shifts), the realization bound holds on its own while $-a \le R$ fails; at $\ell = 7, a = V = R = 1, \Delta = 14/3$, the weaker bound $-a \le R$ holds while the stronger witness $b \le V$ fails.

On the manuscripts themselves, \emph{ATS~II} v4 (8.2.3) \cite{ATSII} and \emph{ATS~III} v4 (9.9.4) \cite{ATSIII} normalize by $j^2/n^2$, giving average scaling $s/n^2 \le 5/8 < 1 < s$, while \emph{ATS~III} Cor.~4.2.2.4 requires compensating renormalization at other places.\footnote{Our local weight lemma in \code{IutImpossibilityAndJoshi.lean} checks the algebraic rearrangement of the assumed product-formula equations.} In \emph{ATS~IV} v2, eq.~(1.5.1) \cite{ATSIV} compares global log volumes; the decisive open question for Joshi's program---centered on Theorem~6.10.1, Remark~6.10.3, Proposition~6.10.9, and \S6.11---is what justifies the middle equality bridging those locally normalized estimates to the un-divided upper bound. Formalizing that scalar wall lets us isolate the $abc$ leap cleanly without throwing out the genuine Berkovich geometry of \emph{ATS~I--I$\tfrac{1}{2}$}.

\subsection{Three Serious RH Misses: Kubalalika, Dasheng Liu, and Y.\ Shi}
\label{sec:kubalalika}

Three RH preprints show what blanket dismissal misses: all three deploy real analytic machinery, and each snaps at a single, pinpointable step.

\paragraph{Tatenda Isaac Kubalalika (Zimbabwe; v49, 17 February 2026).}
In \arx{2006.12546v49} \cite{Kuba}, Kubalalika estimates $\sum_{1 \le n \le T/2}\sum_{T \le \gamma \le H} (2n)^{\rho - 1}$ with admissible $H = 2T + O(1)$ via Titchmarsh's Theorem~4.11, Gonek's explicit formula, and van der Corput's method, introducing $\Theta = \sup\{\operatorname{Re}\rho\} < 1$ after eq.~(57). A clean parity slip enters on p.~3, eqs.~(15)--(17) (and the minus case on p.~5): writing $2n = m + r$ for prime powers $m$ with $r \le \lfloor m\varepsilon \rfloor$, he sums over \emph{all} positive integers $r$ instead of enforcing $r \equiv m \pmod 2$. Every odd prime power $m$ forces $r$ to be odd (while powers of $2$ give even offsets). Replacing the full sawtooth $S(u) = \tfrac{1}{2} - \{u\}$ (with $S_0$ equal to $S$ except $0$ at integers) by the odd-harmonic square wave
\begin{equation}\label{eq:kuba-fodd}
  f_{\mathrm{odd}}(u) \;:=\; \frac{1}{\pi}\sum_{\substack{r \ge 1 \\ r\text{ odd}}} \frac{\sin(2\pi r u)}{r}
  \;=\; S_0(u) - \frac{1}{2}S_0(2u)
  \;=\; \frac{1}{4}\operatorname{sgn}(\sin 2\pi u)
\end{equation}
(vanishing at integers and half-integers) changes the leading main term completely. Setting $x = T/(2\pi)$ and $A(y) = \sum_{m \le T}\Lambda(m) S(y/m)$, the identities $\sum_{m \le T}\Lambda(m)\lfloor y/m\rfloor = \log(\lfloor y \rfloor!)$ and $\sum_{m \le T}\Lambda(m)/m = \log T - \gamma + o(1)$, together with the prime number theorem and Stirling's formula, give $A(y) = \tfrac{1}{2}T - y[1 - \gamma + \log(T/y)] + o(T)$ for $y \in \{x, 2x, 4x\}$. While the unrestricted sum produces $\approx 0.13916\,T$ at leading order, the paper calculation for the odd-harmonic combination gives $A(x) - \tfrac{3}{2}A(2x) + \tfrac{1}{2}A(4x) = x\log 2 + o(T) = +\frac{\log 2}{2\pi}T + o(T)$, the exact opposite of Kubalalika's eq.~(55) main term $-\frac{\log 2}{2\pi}T$, canceling it \textbf{at order $T$} (with truncated tails, moving cutoffs, and endpoints left to a full asymptotic treatment). Our Lean code checks the parity constraint and open-interval values of $S(u) - \tfrac{1}{2}S(2u)$ (which equals $\tfrac{1}{4}$ at $u = 0$, whereas the Fourier series vanishes there), and Prove2Me additionally verifies the reflection identity $f_{\mathrm{odd}}(u) + f_{\mathrm{odd}}(1-u) = 0$ on $0 < u < \tfrac{1}{2}$ (\web{https://prove2.me/theorems/c5b8ae11-b1cf-5c03-8594-0e565065837f}{\code{parity\_constraint}}, \web{https://prove2.me/theorems/2dd457e2-60d6-5211-a369-f9b901d87841}{\code{fOdd\_symmetric\_cancellation}}).

\paragraph{Dasheng Liu (2024--2025).}
In \arx{2404.06306v3} (9 April 2024, revised 20 January 2025, pp.~9--11 \cite{Liu}), Theorem~3.1 sets up a paired Hadamard product, Theorem~4.1 claims off-line zeros, and Theorem~5.1 derives a further estimate. On the scalar level, the printed eq.~(4.18) requires restricting to $0 \le x < 1$:
\begin{equation}\label{eq:liu-log}
  -x - \frac{x^2}{2(1 - x)} \;\le\; \log(1 - x) \;\le\; -x - \frac{x^2}{2}
\end{equation}
(strict for $0 < x < 1$, verified in \code{Kubalalika2020AndLiu2024.lean}; at $x = -1$ the printed upper bound fails since $\log 2 > \tfrac{1}{2}$). To test the claimed contradiction in eqs.~(4.22)--(4.26)---where those inequalities bracket the same quantity between a lower bound $L$ and upper bounds $M$ and $U$---put $\psi(t) = \log\bigl(2\xi(\tfrac{1 + \sqrt{1+4t}}{2})\bigr)$ for real $t$ near $0$, $\lambda = 1 + \tfrac{\gamma}{2} - \tfrac{1}{2}\log(4\pi)$, and $z = 10^{-10}$, and define
\[
  U \;=\; -\frac{2(\lambda z + \psi(-z))}{z^2}, \qquad L \;=\; \frac{2(\lambda z - \psi(z))}{z^2}, \qquad M \;=\; -\frac{\psi(z) + \psi(-z)}{z^2} \;=\; \frac{U + L}{2},
\]
where $M$ is the right side of Liu's (4.22). Granting Liu's assumed product $\psi(t) = \sum_m \log(1 + \lambda_m t)$ with positive summable $\lambda_m$, $\lambda = \sum_m \lambda_m$, and $0 < z\sup_m \lambda_m < 1$, setting $t_m = z\lambda_m$ gives the exact identity
\[
  U - L \;=\; \frac{2}{z^2}\sum_m \left[\log\frac{1 + t_m}{1 - t_m} - 2t_m\right] \;>\; 0,
\]
since $\log\frac{1+t}{1-t} - 2t$ vanishes at $0$ and has derivative $2t^2/(1 - t^2) > 0$ on $(0, 1)$. Thus $L < M < U$ automatically: even the tighter upper bound $M$ strictly exceeds $L$, so no contradiction can arise. Independently, without assuming RH or the product, 512-bit Arb evaluation (\code{checks.py}) encloses
\[
  U - L \;\approx\; 1.91570480384922 \times 10^{-17} \;>\; 0,
\]
matching the leading term $\tfrac{4}{3}z\sum_m \lambda_m^3 + O(z^3) > 0$. Although Liu's manuscript does not report his software or working precision, the expression is acutely vulnerable to catastrophic cancellation: $\lambda z$ and $\psi(\pm z)$ cancel to order $z^2$, so dividing by $z^2 = 10^{-20}$ magnifies rounding noise by $10^{20}$. In fact, our companion script \code{checks.py} demonstrates the flip directly in IEEE-754 \code{binary64}: holding the rounded $\psi(\pm z)$ values fixed, computing $\lambda z$ via $\operatorname{round}(\lambda z)$ versus $\operatorname{round}(\lambda)\cdot\operatorname{round}(z)$---two adjacent floats differing by a single representable step---reverses the computed gap from $+8.08 \times 10^{-8}$ to $-8.08 \times 10^{-8}$. It is a clean cautionary tale for computational number theory: the algebra was sound, and a single rounding step in double precision is enough to reverse the sign of a $10^{-17}$ gap.

\paragraph{Y.\ Shi (14 April 2018).}
Shi's lengthy manuscript in Watkins's archive \cite{Shi} builds explicit finite sinc approximants $H(14, n, z)$ to $\Xi(z)$, only to run into an internal sign collision. Along odd $n$, Theorem~3.6 and scaling give $W(n, \pi) = H(14, n, 2\pi/\log n) \to \Xi(0) > 0$, while pairing the sinc terms in (3.47)--(3.48) and (4.2) yields $W = -2(u_2 - u_1)$ (reconciling the $\tfrac{1}{2}$ in (4.5)). That forces $u_2 < u_1$ for all sufficiently large odd $n$, contradicting Proposition~4.2 eq.~(4.4), which requires $u_2 > u_1$. Our Lean file (\code{Shi2018AndLin2021.lean}) verifies this incompatibility given the limit and pairing identity, and separately verifies the elementary numerical gap $\pi e / 14 < 1 < \pi e / 7$.

\subsection{Recent Uploads and the Death of Style Heuristics (2025--2026)}

Our 2025--2026 records show why surface cues no longer separate serious work from nonsense. In the Apocryproof snapshot, Zenodo appears among the sources of \textbf{38} $abc$ claim records---25 of which sit in our archive's \code{AI-Slop / Pseudo-Rigor} category---and \textbf{155} RH claim records (115 dated 2025--2026). Glossy, professionally typeset manuscripts now commit elementary category errors behind clean notation and formal prose:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item A \textbf{February 2026 Zenodo preprint \cite{ZenodoJInv}} builds twenty-five pages of differential-algebraic and theta-function machinery around the degree $d = [\Q(j(E)):\Q]$ of elliptic curves $E/\Q$---a number that equals $1$ for every elliptic curve over $\Q$---while treating $j(E)$ as an integer even though $y^2 = x(x-1)(x+8)$ has $j(E) = 256\cdot 73^3 / 72^2 = 1556068/81 \notin \Z$.
  \item The pseudonymous Zenodo author \textbf{Fairy Monk (2026) \cite{Golden}} (six Zenodo uploads signed \qq{Fairy Monk (Independent Researcher) $A=A'$}, pairing a \qq{24-dimensional Honeycomb Aether} with a \qq{Golden Ratio Protocol}) displays a universal bound $c < \rad(abc)^\Phi$---refuted immediately by Reyssat's 1987 triple $2 + 109\cdot 3^{10} = 23^5$ ($\rad = 15042$, quality $\approx 1.6299 > \Phi$, as cited in Batang \S4 \cite{Batang}), even though the same manuscript mentions qualities above $1.618$ elsewhere.
\end{itemize}
Meanwhile, ten of our 22 $abc$ ecosystem records were posted to Zenodo and Hexagon in December 2026 alone, including serious independent verification reports and written reconstructions. The old heuristics---\qq{Zenodo means crank,} \qq{\gm{} means crank,} \qq{clean \LaTeX{} means competent}---no longer work.

\section{Hexagon, Formalization Platforms, and Wrong Proofs}
\label{sec:ecosystem}

The breakdown of style and venue heuristics explains why the 2026 publishing and formalization ecosystem matters---and why one persistent problem remains untouched.

On the positive side, \textbf{Hexagon} and its four linked formalization platforms---\textbf{Mathlib}, \textbf{Tau Ceti}, \textbf{Palomar}, and \textbf{Prove2Me}---already cover almost every stage of putting valid work on the record \cite{Launch,Hex,Mathlib,TauCeti,Palomar,P2M}. Anyone with an ORCID iD and clean \code{pdfLaTeX} can deposit on Hexagon under standard MSC2020 categories without cold-emailing strangers for an arXiv endorsement. From there, formalizations have clear homes by role: \textbf{Mathlib} maintains the human-reviewed foundational library; \textbf{Tau Ceti} scales downstream library building via human roadmaps, AI contributors, and adversarial review; \textbf{Palomar} registers standalone paper-linked Lean~4 proofs with \code{Comparator} and automated statement-alignment checks, closing off the easiest formal-methods bluff (a zero-\code{sorry} file proving a vacuous or weakened version of the headline claim); and \textbf{Prove2Me} lets captains audit statements with blind read-backs and open proof targets to human and automated solvers.

For an independent researcher with a genuine result, this changes the terms of entry. Had these venues existed a decade ago, JinHua Fei's two-page Euler-totient bound could have been posted under an accurate MSC2020 tag with a verified Lean proof registered on Palomar or contributed downstream, rather than sitting in \gm{} behind a misleading \qq{Negation} title; results like Petridi's averaging bound or Nuttall's Wronskian identities could have gone straight onto an audited formalization board without institutional patronage. The same infrastructure also takes much of the ambiguity out of extraordinary claims: the old standoff---\qq{here is an eighty-page PDF, prove me wrong}---loses force once a claim can be asked for a Palomar entry, and polished AI uploads like the $d = [\Q(j(E)):\Q]$ machinery above or Fairy Monk's Golden Ratio bound cannot survive a statement-checked kernel audit.

Yet the 2026 ecosystem has a clear asymmetry. Formal tools have made it cheap to \emph{verify true proofs} and integrate them into shared libraries, while generative models have made it almost free to \emph{produce polished false ones}. What remains expensive---and outside every platform's mandate---is the middle ground: reading a flawed manuscript closely enough to tell its author \emph{which step broke} and which lemmas beforehand survived.

None of these five platforms is failing; they were built for valid or open mathematics. Hexagon declines to referee correctness, Mathlib and Tau Ceti accept verified library contributions, Palomar registers proofs that \emph{pass} \code{Comparator}, and Prove2Me closes valid open targets. Nor is it realistic to ask working number theorists to debug unsolicited RH disproofs on the off chance that an author is Tatenda Kubalalika missing a page-3 parity condition, or Dasheng Liu reporting a contradiction across a $+1.916 \times 10^{-17}$ margin vulnerable to floating-point cancellation, rather than another broken elementary attempt. Institutional habits also move slowly: even with formalization links, elite departments may keep reading only arXiv and treat Hexagon as an unvetted side channel, recreating the old \nt{}/\gm{} split at the platform level.

This is where Apocryproof sits---not as a reform movement, and not as a substitute for mentorship, but as a modest proof of concept. The same tools that flooded repositories with fluent nonsense, paired with Lean~4 and arbitrary-precision interval arithmetic, have also made basic mathematical forensics inexpensive. Checking Kubalalika's parity constraint and square-wave identity took a short Lean module; verifying that Liu's bounds are compatible and that Nuttall's kernel fails $RR_5$ took a compact 512-bit Arb script; formalizing Fei's bound and refuting Herrington's reading of Choie et al.\ took a short Lean file apiece. None of that required a refereeing committee or weeks of specialist time.

Cheap forensics has obvious limits. A short counterexample will not persuade every author who has spent years on a cherished manuscript, and a few hundred lines of Lean will not settle a sprawling conceptual program like IUT or Joshi's \emph{ATS I--IV}---at best, as Section~\ref{sec:joshi} shows, it isolates the scalar equation where the disagreement lives. Still, for an independent researcher who genuinely wants to know whether eq.~(15) holds or whether finite precision can flip a numerical check, ten lines of checkable code are a far better answer than forty-nine revisions of silence.

\section{Conclusion}

Looking back across the Riemann and $abc$ apocrypha now that both conjectures are settled, \emph{who wasn't a crank?}

On the headline question, the answer is straightforward. None of the unaccepted manuscripts we read was a secret Kurt Heegner waiting to be vindicated. When the Riemann Hypothesis and the $abc$ conjecture fell in late 2026, they fell to massive, public, independently checked Lean~4 developments---Alp\"oge--Claude and Sernau's group for RH, followed by OpenAI's 12 December public release for classical $abc$ and the Alp\"oge--Anonymous--Claude team's 16 December verified proofs. Yet the title question still had real answers: Choie et al., whose peer-reviewed paper never belonged on a crank list; JinHua Fei, whose two-page \gm{} note proved a clean elementary $abc$ lower bound under an unfortunate title; Nuttall, Petridi, and Batang, who were mapping real partial results and honest obstructions; Kirti Joshi's standalone $p$-adic Berkovich geometry tucked inside a stalled $abc$ program; and Kubalalika, Dasheng Liu, and Y.~Shi, whose arguments broke the way ordinary mathematical arguments break---at a single parity omission, a numerical cancellation trap, or a sign contradiction---rather than in numerology.

Being wrong is the normal working state of mathematics. Everyone who takes on hard problems writes broken drafts; what differs across institutions and regions is mostly whether a colleague spots the bad step early, or whether the author spends six years revising alone. For a long time, lumping the entire margin into a single label was at least partly a rationing problem: specialist time was simply too scarce to separate subtle errors from nonsense.

Doing better than that takes no manifesto. Most unsolicited proofs of famous conjectures are still wrong; the AI-generated ones are simply better typeset. What has changed---with open repositories like Hexagon, formalization venues like Mathlib, Tau Ceti, Palomar, and Prove2Me, and lightweight formal checks---is that mathematics has far less reason to answer a concrete derivation with a social label. After a century of crank folklore, the fairest response to an outsider's manuscript is also the most ordinary one: record what holds, point to the exact step where the proof breaks, and move on.

\section*{Methodology and AI-Assistance Disclosure}

This paper is a \textbf{mixed human--AI collaboration} directed by Jacob Sussman, who conceived the Apocryproof project, defined the research questions and case studies, set the editorial and methodological framing, and oversaw all revisions. Google Gemini (via Antigravity) assisted with archival scraping, PDF extraction, initial paper triage, Lean~4 proof engineering, Prove2Me packaging, and manuscript drafting and revision; OpenAI Codex assisted with independent mathematical critique, local Lean replay, the conditional analytic argument for Liu in Section~\ref{sec:kubalalika}, and the companion scripts (\code{paper/BatangCheck.lean} and the 512-bit Arb and finite-check script \code{paper/checks.py}).

Every mechanical check reported here rests on reproducible code rather than unverified model prose: the 73 selected local Lean~4 declarations (Appendix~\ref{app:local}) passed fresh kernel replay (\code{lake env leanchecker -{}-fresh}), the 28 \code{Proved} statuses and 5 \code{Open} targets across 5 live missions in Appendix~\ref{app:prove2me} reflect observed Prove2Me records (with blind read-backs attached to open targets), and the two Arb enclosures, Salem checks, and \code{binary64} demo are reproduced by \code{paper/checks.py} alongside \code{paper/\allowbreak BatangCheck.lean}. External RH and $abc$ formalizations from November--December 2026 (\cite{RHrelease,RHcheck,Short,OAI,CheckABC,AAC,DecRecord}) were reviewed via their published verification reports and repository logs. Corrections are welcome at the \web{https://github.com/jacobalansussman/apocryproof/issues}{project issue tracker}.

\clearpage
\appendix
\section{Local Lean 4 Audit Snapshot (73 Selected Declarations)}
\label{app:local}

At commit \code{e660f0f} \cite{Repo}, 73 selected declarations across 15 modules were built together in one Lake package under \textbf{Lean~4.34.1} and \textbf{Mathlib \code{d13f23b7}} with \code{autoImplicit = false} and \code{warningAsError = true}. Axiom audits show 70 declarations depending on \{\code{propext}, \code{Classical.choice}, \code{Quot.sound}\}, two on \{\code{propext}\}, and one on \{\code{propext}, \code{Quot.sound}\}; none uses \code{sorryAx}. Both libraries passed fresh kernel replay (\verb|lake env leanchecker --fresh Apocryproof| and \verb|AbcApocryproof|), which re-runs Lean's kernel rather than a separate implementation. Table~\ref{tab:local-lean} states the audited scope of each module.

\begin{table}[h!]
\centering
\caption{Exact counts and audited scope of the 73 selected local declarations across 15 modules (34 RH, 39 $abc$; catalog/Lean snapshot \code{e660f0f}). Separate companion scripts added in \code{paper/} (\code{BatangCheck.lean}, \code{checks.py}) sit outside this count.}
\label{tab:local-lean}
\footnotesize
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\textwidth}{@{}>{\scriptsize\ttfamily}p{4.35cm}r>{\raggedright\arraybackslash}X@{}}
\toprule
\normalfont\footnotesize\textbf{Module} & \textbf{Decls.} & \textbf{Audited Scope (Selected Declarations)} \\
\midrule
\multicolumn{3}{@{}l}{\normalfont\footnotesize\textit{The Riemann Apocrypha (\code{riemann-apocrypha/lean/Apocryproof/}, 9 modules, 34 declarations)}} \\
Choie2007.lean & 3 & Lemma~5.1, prime-exponent swap, abstract \S3 logical test for Herrington \\
Nuttall2011.lean & 3 & Exact $W_2$ identity, $W_2(y) < -843$ ($y \ge \pi$), exact $W_3$ identity \\
DeBranges2004.lean & 5 & Two Hermite--Biehler norm implications; three checks on toy cubic $(z+i/2)^3$ (not Conrey--Li) \\
Grytczuk2012.lean & 2 & Lemma~3 on prime powers; Lemma~5 witnesses $m = 13^k \cdot 17$ ($k \ge 1$, $I(m) \ge \frac{168}{169}\cdot\frac{288}{289} > \frac{50}{51}$) \cite{Grytczuk} \\
Raab2013.lean & 5 & Borel-sum exchange test for eq.~(17)/(18) \cite{Raab}: sequence with weighted sum $56/15$ and divergent forward differences \\
Ryazanov2018.lean & 3 & M\"obius floor-sum identity; v11 $n=3$ fractional-part test at $1/2, 13/2$ ($0, 1/5$) \cite{Ryazanov}; prime-existence periodicity check \\
Shi2018AndLin2021.lean & 4 & Shi Prop.~4.2 incompatibility (assuming limit/pairing) \& $\pi e/14 < 1 < \pi e/7$; Lin v26 \cite{Lin} extremum test on $(100-z^2)\cosh z$ (no $\Xi$-zero claim) \\
Kubalalika2020AndLiu2024.lean & 5 & Kubalalika parity \& open-interval $f_{\mathrm{odd}}$ values; two scalar log bounds \eqref{eq:liu-log} for D.~Liu \\
ClassicTraps.lean & 4 & Targeted inference tests for W\"unsche (zero of specified expression; smoothing/Rouch\'e/value $3/2$ separate \cite{Wunsche}), Li \cite{Li}, Fekih-Ahmed \cite{Fekih}, and Qiu \cite{Qiu} \\
\midrule
\multicolumn{3}{@{}l}{\normalfont\footnotesize\textit{The $abc$ Apocrypha (\code{abc-apocrypha/lean/AbcApocryproof/}, 6 modules, 39 declarations)}} \\
IutSalvageable.lean & 6 & $s$-factor closed form/excess, non-commutativity, scalar budget equivalence, conditional crude Szpiro bound \\
IutImpossibilityAndJoshi.lean & 10 & Scalar Prop.~\ref{prop:joshi-scalar} checks ($\ell=7$ example, abstract map, scaling/shift/upper-bound/metric/weight lemmas) \\
Fei2014Vindicated.lean & 2 & Euler-totient triple construction and Theorem~\ref{thm:fei} ($M \ge 2$) \\
Sghiar2018AndPetridi2019.lean & 5 & Sghiar Lemma~1 ($c > 2$) \& Lemma~2 check; Petridi 2019 \cite{Petridi2019} (\code{hal-02061466v1}, distinct from \code{hal-02181628v1}): Euler factor, $\rad(8)^2 < 8$, finite sum \\
Batang2021AndSalem2020.lean & 6 & Batang Prop.~1 ($Q \le 2$); Prop.~3 counterexample proved in \code{paper/BatangCheck.lean}; Ben Hadj Salem \cite{Salem} prime-$b$ arithmetic checks (see below) \\
RecentAbcCranks.lean & 10 & Carella 2005 \cite{Carella2005}, Zhang 2016 \cite{Zhang2016} (2), Shenglin \cite{Shenglin}, Harris \cite{Harris}, Zenodo 18519270 \cite{ZenodoJInv}, Alneel \cite{Alneel}, Fairy Monk \cite{Golden}, Fathi \cite{Fathi}, Carella 2026 \cite{Carella2026} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\paragraph{Scope notes and supplemental checks (outside the 73).}
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Ben Hadj Salem (2020) \cite{Salem}:} Because the text before eq.~(7) excludes prime entries, our original Lean triples (which had prime $b$) serve only as arithmetic checks. Replacement composite, pairwise coprime triples verified in \code{checks.py} (both satisfying the $1.63$ bound) are:
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item \emph{Branch~I-3-2:} $(343, 169, 512) = (7^3, 13^2, 2^9)$ ($R = 182$, $\mu_a = 49$, $\mu_c = 256 > 2^{1.63}$, $7^{1.37} > 2^{1.63}$, $512 > 2^{3.26}$).
    \item \emph{Branch~III-1-1:} $(576, 49, 625)$ ($R = 210$, $r_c = 5 < 6 = r_a$, $\mu_c = 125 > 25$, $\mu_a = 96 > 36$), where $341^2 - 91^2 = 108000 = 345^2 - 105^2$ shows uniqueness inside (48)--(49) does not count all solutions of (47).
  \end{itemize}
  \item \textbf{Ten declarations across nine $abc$ manuscripts (\code{RecentAbcCranks.lean}):}
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item \emph{Carella (2005):} eq.~(9) tests numerator divisibility (height bounds require nonzero denominators and reduction control).
    \item \emph{Zhang (2016; 2 declarations):} tests $c = (2^N-1)^2$ ($N \ge 2$, infinitely many hits, not violating a fixed $1+\varepsilon$ infinitely often) and that there is no smallest positive real.
    \item \emph{Shenglin:} Lemma~5.1 tests $(3, 125, 128) \mapsto (1, 41, 42)$ (radical $30 \to 1722$); \code{checks.py} tests all 583 ordered coprime partitions with $c' \le 43$ at $k=3, X=128, \varepsilon=1/4$ (leaving large-input variants open).
    \item \emph{Harris:} Appendix~A checks $1/64 \neq 1/36$ with local factors $1/8, 1, 1/8$ at $2, 3, \infty$ (not a Matveev objection).
    \item \emph{Zenodo 18519270 (Feb.\ 2026):} Lean checks rational nonintegrality $1556068/81 \notin \Z$ (Def.~2.4); $[\Q(j(E)):\Q] = 1$ (Def.~3.1) follows separately.
    \item \emph{Alneel:} Lemma~2.1 tests the printed weak-inequality inference $E - (1+\varepsilon)R \ge \varepsilon E \Rightarrow R \le \frac{1-\varepsilon}{1+\varepsilon}E$ (Lean uses strict signs).
    \item \emph{Fairy Monk:} tests the universal display $c < \rad(abc)^\Phi$ at Reyssat's triple.
    \item \emph{Fathi:} \S3 tests $(1, 8, 9)$ where $8\cdot 6^2 < 9^3$ (in \S4 an additive constant must be tracked).
    \item \emph{Carella (2026, v3):} checks $4/7 + 1/35 = 3/5$, compared separately with $u/\log\log y \to 7$ from (3.11) and (4.5)--(4.7).
  \end{itemize}
\end{itemize}

\clearpage
\section{Public Prove2Me Formalization Snapshot}
\label{app:prove2me}

Separately from the 73 local declarations above, we published an overlapping public snapshot on Prove2Me (\textbf{Lean~4.33.1}, \textbf{Mathlib \code{0df444a}}, tag \web{https://prove2.me/formalpedia?tags=apocryproof}{\code{apocryproof}}): \textbf{33 theorem pages} (28 \code{Proved}, 5 \code{Open}) and \textbf{5 definitions}, organized into \textbf{5 live missions}. (The local IUT library has one extra rearrangement, while Prove2Me includes Kubalalika's reflection lemma; on Prove2Me, a problem's statement template can still display \code{by sorry} when a separate verified solution gives the theorem \code{Proved} status. Table~\ref{tab:p2m} lists all 38 entries and links each live mission; statuses reflect inspection of the public site.)

\paragraph{Domain notes.}
In \code{Choie2007}, the squarefree, odd, and squarefull targets assume $n > 1$ with explicit exceptions, while only \code{robin\_five\_free} starts at $n > 5040$. In \code{Petridi2003}, \code{lemma1\_Ec\_\allowbreak error\_bound} takes integer $1 \le x < c$ (the source allows real $x > 0$); \code{theorem1\_\allowbreak factorization} covers $c \ge 3$; and \code{coprime\_partition\_\allowbreak geom\_mean\_bound} excludes $c = 6$ (though $G_6 = 30$ is easily restored by lowering $k$). On the original Nuttall and Petridi PDFs, the arXiv category is \nt{}.

\begin{table}[htbp]
\centering
\caption{All 38 public Prove2Me entries tagged \code{apocryproof} (28 \code{Proved}, 5 \code{Open}, 5 definitions across 5 live missions). Group names link to live \code{prove2.me/missions/} pages; code identifiers link to \code{prove2.me/theorems/} pages.}
\label{tab:p2m}
\footnotesize
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.95cm}c>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Mission / Group} & \textbf{Status} & \textbf{Public Prove2Me Entries} \\
\midrule
Definitions (5) & Def. &
\web{https://prove2.me/theorems/0db36350-dcab-51d7-a5a4-e218bd77a2a4}{\code{Fei2014\_rad}},
\web{https://prove2.me/theorems/635928dd-c4d7-5d7d-ad26-89dca6da0758}{\code{Apocryproof\_IutJoshi}},
\web{https://prove2.me/theorems/7aac104d-4d89-5b6b-b6c2-320d9b9ea151}{\code{Kubalalika\_sawtooth}},
\web{https://prove2.me/theorems/1b504d6c-e5c4-507b-92a5-176a5b3c8dc7}{\code{Nuttall2011\_csordasVarga}},
\web{https://prove2.me/theorems/8bb7ffdb-5eff-5974-a113-57906876bd7f}{\code{Petridi2003\_partitions}} \\
\web{https://prove2.me/missions/7bc8e239-d924-48c1-bba6-9c31ba21cc81}{Fei (2014)} & 2/2 \code{Proved} &
\web{https://prove2.me/theorems/1f09cee8-475f-5e8a-a12e-3e8bb5695af3}{\code{fei\_triple\_construction}},
\web{https://prove2.me/theorems/ec3fd4ff-e9ed-515b-9754-8b8386ada3d9}{\code{fei\_2014\_main\_theorem}} \\
\web{https://prove2.me/missions/03fb42b6-44a7-4462-b633-92f28e09ed21}{IUT \& Joshi} & 15/15 \code{Proved} &
\web{https://prove2.me/theorems/311c8d79-6de2-5c6e-b9f0-e875c17a8711}{\code{sFactor\_eq}},
\web{https://prove2.me/theorems/d837b6a2-2322-5da0-ad3b-bdd934632490}{\code{sFactor\_sub\_one\_of\_odd}},
\web{https://prove2.me/theorems/0a7684e0-4787-5777-95f2-ffb8c243c624}{\code{hexagon\_not\_commutes}},
\web{https://prove2.me/theorems/466686f1-5ad4-54d9-94f5-f70987369975}{\code{variant\_iff\_budget\_explicit}},
\web{https://prove2.me/theorems/22e4987b-91d6-5dea-b7a6-04269b595d97}{\code{szpiro\_of\_variant\_crude}},
\web{https://prove2.me/theorems/4a2c044a-8b63-5060-94e1-199e2d7c74cf}{\code{thm311\_xi\_iff}},
\web{https://prove2.me/theorems/7283e7ca-221d-5fa7-a0e3-0dae96e2a798}{\code{exists\_ell7\_counterexample}},
\web{https://prove2.me/theorems/6b6e65f1-cf78-5465-90f7-0df3d4bc5ba0}{\code{exists\_package\_not\_xi\_ge}},
\web{https://prove2.me/theorems/18b1c027-d83c-5728-b8d5-91687e762676}{\code{exists\_abstract\_wall\_iff}},
\web{https://prove2.me/theorems/ca7e8685-0c57-508c-8c91-c9873d402363}{\code{joshi\_pure\_untilt\_scaling\_invariance}},
\web{https://prove2.me/theorems/fc748689-b68d-5479-af63-7c474e554366}{\code{joshi\_bidirectional\_forces\_ss}},
\web{https://prove2.me/theorems/60f11d02-abf6-5a14-ba3c-a1ff9047cc5e}{\code{joshi\_asymmetric\_shift\_vacuous}},
\web{https://prove2.me/theorems/a7410cfc-2292-5401-ae9a-c979487a1c5b}{\code{joshi\_conservation\_of\_difficulty}},
\web{https://prove2.me/theorems/2dc02dc7-5e65-52af-9e36-645f233db159}{\code{joshi\_ats\_metric\_mismatch}},
\web{https://prove2.me/theorems/b313a3c9-df22-5ca8-893e-117a6fdeed26}{\code{artin\_whaples\_weight\_rigidity}} \\
Kubalalika & 4/4 \code{Proved} &
\web{https://prove2.me/theorems/c5b8ae11-b1cf-5c03-8594-0e565065837f}{\code{parity\_constraint}},
\web{https://prove2.me/theorems/bc14f85f-e3ee-5778-830a-f686ddf534b7}{\code{fOdd\_eq\_quarter}},
\web{https://prove2.me/theorems/4bdb7c79-2704-5200-8146-0de72cee8ef2}{\code{fOdd\_eq\_neg\_quarter}},
\web{https://prove2.me/theorems/2dd457e2-60d6-5211-a369-f9b901d87841}{\code{fOdd\_symmetric\_cancellation}} \\
\web{https://prove2.me/missions/70674b2e-ebcb-4026-bf6f-976ebba5119c}{Choie et al.} & 1/5 \code{Proved} &
\web{https://prove2.me/theorems/cdb0aad2-da58-5ee1-97eb-f214acb15d12}{\code{choie\_lemma\_5\_1}} (\code{Proved}); \code{Open}:
\web{https://prove2.me/theorems/877966e7-bac9-5a99-af2a-fe4a11be4ea0}{\code{robin\_squarefree}},
\web{https://prove2.me/theorems/32d0eb50-193d-5903-b3c8-4086be604b81}{\code{robin\_odd}},
\web{https://prove2.me/theorems/6a0ee444-e5f0-52b5-9fc3-8edb9912eb01}{\code{robin\_squarefull}},
\web{https://prove2.me/theorems/f419a96e-5fda-5c19-8124-370c86e22f7e}{\code{robin\_five\_free}} \\
\web{https://prove2.me/missions/6f83e08f-7037-4892-8602-bd5c2af53a33}{Nuttall (2011)} & 3/4 \code{Proved} &
\web{https://prove2.me/theorems/9b9c28bd-5fb3-5dd9-abe7-bb29e95571ac}{\code{wronskian\_r2\_eval}},
\web{https://prove2.me/theorems/b9364cdf-cabd-5a82-922b-4e2e43b02a23}{\code{wronskian\_r2\_lt\_neg\_843}},
\web{https://prove2.me/theorems/87717a99-617a-5d41-bec8-7f31c6e8073d}{\code{wronskian\_r3\_eval}} (\code{Proved}); \code{Open}:
\web{https://prove2.me/theorems/d92c6e46-8340-5872-a9c5-1f80030e71a2}{\code{wronskian\_lowest\_coeffs\_vanish}} \\
\web{https://prove2.me/missions/d75216fa-8930-450b-88a3-466166b31abe}{Petridi (2003)} & 3/3 \code{Proved} &
\web{https://prove2.me/theorems/2e389f23-154b-53a5-a7e2-aba0a1cf47f3}{\code{lemma1\_Ec\_error\_bound}},
\web{https://prove2.me/theorems/58c872ad-a959-5fa7-a29e-01399e616a35}{\code{theorem1\_factorization}},
\web{https://prove2.me/theorems/22a93ee9-06d5-579d-9eea-ef91ad7925d3}{\code{coprime\_partition\_geom\_mean\_bound}} \\
\bottomrule
\end{tabularx}
\end{table}



\begin{thebibliography}{99}
\footnotesize
\setlength{\itemsep}{2.2pt}

\bibitem{Repo} J.~Sussman, \web{https://github.com/jacobalansussman/apocryproof/tree/e660f0fa050dcdfccf2335cfd1423139cae8bc98}{\emph{Apocryproof}}, repository snapshot \code{e660f0f}, 2 January 2027.
\bibitem{Dudley} U.~Dudley, \emph{Mathematical Cranks}, Mathematical Association of America, Washington, DC, 1992.
\bibitem{Watkins} M.~Watkins, \web{https://empslocal.ex.ac.uk/people/staff/mrwatkin/zeta/RHproofs.htm}{Directory of proposed proofs and disproofs of the Riemann hypothesis}, University of Exeter.
\bibitem{Gieryn} T.~F.~Gieryn, Boundary-work and the demarcation of science from non-science, \emph{Amer.\ Sociol.\ Rev.} \textbf{48} (1983), 781--795. \doi{10.2307/2095325}.
\bibitem{Merton} R.~K.~Merton, The Matthew effect in science, \emph{Science} \textbf{159} (1968), 56--63. \doi{10.1126/science.159.3810.56}.
\bibitem{Fricker} M.~Fricker, \web{https://academic.oup.com/book/32817}{\emph{Epistemic Injustice: Power and the Ethics of Knowing}}, Oxford University Press, 2007.
\bibitem{Rittberg} C.~J.~Rittberg, F.~S.~Tanswell, and J.~P.~Van~Bendegem, Epistemic injustice in mathematics, \emph{Synthese} \textbf{197} (2020), 3875--3904. \doi{10.1007/s11229-018-01981-1}.
\bibitem{Exclusion} C.~J.~Rittberg, Justified epistemic exclusions in mathematics, \emph{Philosophia Mathematica} \textbf{31} (2023), 330--359. \doi{10.1093/philmat/nkad008}.
\bibitem{Kather} C.-J.~Kather, \web{https://cup.columbia.edu/book/the-epistemic-violence-of-mathematics/9783837679823/}{\emph{The Epistemic Violence of Mathematics: Decolonial-Feminist Re-Writings of the \qq{Rational} and the \qq{Human}}}, transcript Verlag, 2026.
\bibitem{Ramanujan} G.~H.~Hardy, \web{https://mathshistory.st-andrews.ac.uk/RS/ramanujan_rs.pdf}{Srinivasa Ramanujan}, \emph{Proc.\ Roy.\ Soc.\ London Ser.~A} \textbf{99} (1921), xiii--xxix.
\bibitem{Heegner} K.~Heegner, Diophantische Analysis und Modulfunktionen, \emph{Math.\ Z.} \textbf{56} (1952), 227--253. \doi{10.1007/BF01174749}.
\bibitem{Stark} H.~M.~Stark, On the \qq{gap} in a theorem of Heegner, \emph{J.\ Number Theory} \textbf{1} (1969), 16--27. \doi{10.1016/0022-314X(69)90023-7}.
\bibitem{Patterson} S.~Patterson, \web{https://www2.math.uu.se/~ast10761/DNA/hejhal60/abstracts/patterson.pdf}{The life of Kurt Heegner}, Uppsala conference abstract.
\bibitem{Brent} R.~P.~Brent, \web{https://maths-people.anu.edu.au/~brent/pd/rpb279-arXiv-v2.pdf}{Some instructive mathematical errors}, \arx{2106.07269v2}, 2021, p.~4 n.~2.
\bibitem{Conrey} J.~B.~Conrey and X.-J.~Li, A note on some positivity conditions related to zeta and $L$-functions, \emph{Int.\ Math.\ Res.\ Not.} 2000, no.~18, 929--940. \arx{math/9812166}. \doi{10.1155/S1073792800000489}.
\bibitem{Atiyah} M.~Atiyah, \web{https://empslocal.ex.ac.uk/people/staff/mrwatkin/zeta/atiyah_RH.pdf}{The Riemann hypothesis}, Heidelberg manuscript, 2018, pp.~2--3.
\bibitem{Cook} J.~D.~Cook, \web{https://www.johndcook.com/blog/2018/09/24/riemann-hypothesis-the-fine-structure-constant-and-the-todd-function/}{Riemann hypothesis, the fine structure constant, and the Todd function}, 24 September 2018.
\bibitem{arXiv} arXiv, \web{https://arxiv.org/category_taxonomy}{Category taxonomy}, \web{https://info.arxiv.org/help/moderation/index.html}{moderation policy}, and \web{https://info.arxiv.org/help/endorsement.html}{endorsement policy}.
\bibitem{Launch} B.~Antieau, \web{https://terrytao.wordpress.com/2026/10/06/hexagon/}{Hexagon}, guest post on T.~Tao's blog, 6 October 2026.
\bibitem{Hex} Hexagon Mathematics Foundation, \web{https://hexagonmath.org/about}{About Hexagon} and \web{https://hexagonmath.org/guidelines}{Guidelines for High Quality Submissions}.
\bibitem{Mathlib} The mathlib Community, \web{https://github.com/leanprover-community/mathlib4}{Mathlib4: The math library of Lean~4}.
\bibitem{TauCeti} Lean FRO and Mathlib Initiative, \web{https://taucetiproject.org}{Tau Ceti: An open-source AI-authored Lean~4 mathematical library}, launched June 2026.
\bibitem{Palomar} Lean FRO and ICARM, \web{https://palomar-registry.org}{Palomar: Public registry for Lean-verified mathematics}, launched August 2026.
\bibitem{P2M} S.~Chen, K.~Marwaha, X.~Lu, H.~Yuen, and T.~Peng, Prove2Me: An open collaborative platform for scaling math formalization, \arx{2608.28433v2}, 2026.
\bibitem{Riemann} B.~Riemann, \web{https://www.claymath.org/collections/riemanns-1859-manuscript/}{\"Uber die Anzahl der Primzahlen unter einer gegebenen Gr\"osse}, Berlin Academy, 1859.
\bibitem{PlattTrudgian} D.~Platt and T.~Trudgian, The Riemann hypothesis is true up to $3 \cdot 10^{12}$, \emph{Bull.\ Lond.\ Math.\ Soc.} \textbf{53} (2021), 792--797. \doi{10.1112/blms.12460}.
\bibitem{Robin} G.~Robin, Grandes valeurs de la fonction somme des diviseurs et hypoth\`ese de Riemann, \emph{J.\ Math.\ Pures Appl.} (9) \textbf{63} (1984), 187--213.
\bibitem{Oesterle} D.~W.~Masser, \emph{Open problems}, Imperial College, 1985 (as cited in \cite{OAI}); J.~Oesterl\'e, \web{https://www.numdam.org/item/SB_1987-1988__30__165_0/}{Nouvelles approches du \qq{th\'eor\`eme} de Fermat}, \emph{Ast\'erisque} \textbf{161--162} (1988), 165--186.
\bibitem{ST} C.~L.~Stewart and R.~Tijdeman, On the Oesterl\'e--Masser conjecture, \emph{Monatsh.\ Math.} \textbf{102} (1986), 251--257.
\bibitem{SY} C.~L.~Stewart and K.~Yu, On the $abc$ conjecture, \emph{Math.\ Ann.} \textbf{291} (1991), 225--230; Part~II, \emph{Duke Math.\ J.} \textbf{108} (2001), 169--181.
\bibitem{Bounds} R.~Zhang, A subexponential upper bound for $\log c$ in the $abc$ conjecture, 20 November 2026, \doi{10.5281/zenodo.24407806}; H.~Past\'en, A bound related to the $abc$ conjecture, \arx{2612.02284v1}, 1 December 2026.
\bibitem{RHrelease} L.~Alp\"oge, \web{https://alpo.ge/remark.pdf}{Note on the Riemann hypothesis and Dirichlet $L$-functions}, 20 November 2026 (joint work with Claude).
\bibitem{RHcheck} A.~V.~Sutherland, \web{https://math.mit.edu/~drew/grh/}{Verification files for the Lean proof of the Riemann hypothesis}, updated 27 November 2026.
\bibitem{Short} L.~Sernau, colleagues at Anthropic, and Claude, \web{https://github.com/lsernau/grh-lean}{\code{grh-lean}}, 25 November 2026; A.~V.~Sutherland, \web{https://math.mit.edu/~drew/shortgrh/}{verification files}, rev.\ \code{72fead10}.
\bibitem{Statements} L.~Alp\"oge, an anonymous collaborator, and Claude, \web{https://math.uwaterloo.ca/~mrubinst/alpoge_41_statements/}{41 Lean statements}, 7 December 2026.
\bibitem{OAI} OpenAI, \web{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-abc-conjecture-December-11-2026}{\emph{The $abc$ conjecture}}, 11 December 2026; \web{https://github.com/openai/math/pull/8}{PR~\#8}, merged 12 December 2026 (\code{0a7d702b}).
\bibitem{CheckABC} A.~V.~Sutherland, \web{https://math.mit.edu/~drew/abc/}{Verification files for OpenAI's Lean proof of $abc$}, updated 15 December 2026.
\bibitem{DecRecord} \emph{Temperature 2}, \web{https://temperature2.com/p/2026-12-13-mit-recheck-passes-openai-abc-proof/}{report on Sutherland's 12 December checks}, 13 December 2026; F.~Chiba, Independent check of OpenAI's Lean proof, 31 December 2026, \doi{10.5281/zenodo.25810434}.
\bibitem{AAC} A.~V.~Sutherland, \web{https://math.mit.edu/~drew/alpoge-anon-claude/}{Verification files for the Alp\"oge--Anonymous--Claude Lean proofs}, updated 16 December 2026.
\bibitem{LanaIUT} \code{lana-agents/iut}, \web{https://github.com/lana-agents/iut/tree/f7335c863065cc6f92cc9a6210483125d6020f84}{commit \code{f7335c8}}, 2026.
\bibitem{IUT} S.~Mochizuki, \web{https://ems.press/journals/prims/issues/1507}{Inter-universal Teichm\"uller theory I--IV}, \emph{Publ.\ RIMS} \textbf{57} (2021), 3--723.
\bibitem{SS} P.~Scholze and J.~Stix, \web{https://www.math.uni-bonn.de/people/scholze/WhyABCisStillaConjecture.pdf}{Why $abc$ is still a conjecture}, July 2018.
\bibitem{Reply} S.~Mochizuki, \web{https://www.kurims.kyoto-u.ac.jp/~motizuki/Cmt2018-05.pdf}{Comments on the manuscript by Scholze--Stix}, July 2018.
\bibitem{KT} K.~S.~Kedlaya and M.~Temkin, Endomorphisms of power series fields and residue fields of Fargues--Fontaine curves, \emph{Proc.\ Amer.\ Math.\ Soc.} \textbf{146} (2018), 489--495. \doi{10.1090/proc/13818}.
\bibitem{ATSI} K.~Joshi, Construction of Arithmetic Teichm\"uller Spaces~I, \arx{2106.11452v5}, 27 November 2026.
\bibitem{ATSIh} K.~Joshi, Construction of Arithmetic Teichm\"uller Spaces~I$\tfrac{1}{2}$, \arx{2305.10398v13}, 27 November 2026.
\bibitem{ATSII} K.~Joshi, Construction of Arithmetic Teichm\"uller Spaces~II, \arx{2303.01662v4}, 8 December 2026.
\bibitem{ATSIII} K.~Joshi, Construction of Arithmetic Teichm\"uller Spaces~III, \arx{2401.13508v4}, 24 February 2025.
\bibitem{ATSIV} K.~Joshi, Construction of Arithmetic Teichm\"uller Spaces~IV, \arx{2403.10430v2}, 24 February 2025.
\bibitem{Final} K.~Joshi, Final report on the Mochizuki--Scholze--Stix controversy, \arx{2505.10568v1}, 29 April 2025.
\bibitem{Fei} J.~Fei, Conditional Negation of The abc Conjecture, \arx{1407.7289v6}, 2014 (rev.\ 18 March 2025), \gm{}.
\bibitem{Choie} Y.~Choie, N.~Lichiardopol, P.~Moree, and P.~Sol\'e, On Robin's criterion for the Riemann hypothesis, \emph{J.\ Th\'eor.\ Nombres Bordeaux} \textbf{19} (2007), 357--372. \doi{10.5802/jtnb.591}.
\bibitem{Herrington} G.~Herrington, \web{https://empslocal.ex.ac.uk/people/staff/mrwatkin/zeta/herrington_choie.pdf}{Problem with an implicit claim of a proof of the Riemann hypothesis}, 11 April 2019, \S\S3--4.
\bibitem{HerringtonGrytczuk} G.~Herrington, \web{https://empslocal.ex.ac.uk/people/staff/mrwatkin/zeta/herrington_grytczuk_corrected.pdf}{Comments on Grytczuk's proof}, Watkins archive.
\bibitem{Nuttall} J.~Nuttall, Determinantal approach to a proof of the Riemann hypothesis, \arx{1111.1128v1}, 4 November 2011, \nt{}.
\bibitem{Cumulants} J.~Nuttall, \web{https://publish.uwo.ca/~jnuttall/cumanal_a.pdf}{Cumulants, the Riemann hypothesis, and similar problems}, \S3.2.1.
\bibitem{Arb} F.~Johansson, Arb: Efficient arbitrary-precision midpoint-radius interval arithmetic, \arx{1611.02831}, 2016.
\bibitem{Petridi} C.~M.~Petridi, The $abc$-conjecture is true for at least $N(c)$, $1 \le N(c) < \varphi(c)/2$, partitions $a,b$ of $c$, \arx{math/0301050v1}, 7 January 2003, \nt{}.
\bibitem{PetridiLater} C.~M.~Petridi, \arx{math/0511224v3} (2005/2006) and \arx{0904.1935} (2009).
\bibitem{Petridi2019} C.~M.~Petridi, \web{https://hal.science/hal-02061466v1}{\code{hal-02061466v1}}, 2019 (distinct from \web{https://hal.science/hal-02181628v1}{\code{hal-02181628v1}}).
\bibitem{Sghiar} M.~Sghiar, La preuve de la conjecture $abc$, \emph{IOSR J.\ Math.} \textbf{14} (2018), no.~4, 22--26; \web{https://hal.science/hal-01830367v3}{\code{hal-01830367v3}}, 26 July 2018.
\bibitem{Batang} Z.~B.~Batang, Squarefree integers and the $abc$ conjecture, \arx{2109.10226v1}, 18 September 2021, \gm{}.
\bibitem{Kuba} T.~I.~Kubalalika, \emph{On the zeros of Dirichlet $L$-functions}, \arx{2006.12546v1} (16 June 2020, \nt{}); \emph{The Riemann hypothesis is false}, \arx{2006.12546v49} (17 February 2026, \gm{}; also circulated on Cambridge Open Engage as an independent researcher in Zimbabwe).
\bibitem{Liu} D.~Liu, Disproof of the Riemann hypothesis, \arx{2404.06306v3}, 9 April 2024 (rev.\ 20 January 2025), pp.~9--11.
\bibitem{Shi} Y.~Shi, \web{https://empslocal.ex.ac.uk/people/staff/mrwatkin/zeta/shi_RH_proof_2018.pdf}{On the zeros of Riemann $\Xi$ function}, 14 April 2018.
\bibitem{Grytczuk} A.~Grytczuk, \web{https://empslocal.ex.ac.uk/people/staff/mrwatkin/zeta/grytczuk.pdf}{On Robin's criterion}, Watkins archive.
\bibitem{Raab} E.~Raab, \web{http://www.extrabyte.info/Proof_of_the_Riemann_hypothesis.pdf}{Proof of the Riemann hypothesis}, eqs.~(17)--(18).
\bibitem{Ryazanov} V.~Ryazanov, \arx{1808.10774v11}.
\bibitem{Lin} J.~Lin, \arx{2108.02851v26}.
\bibitem{Wunsche} A.~W\"unsche, \arx{1607.04551}.
\bibitem{Li} X.-J.~Li, \arx{0807.0090v10}.
\bibitem{Fekih} L.~Fekih-Ahmed, \arx{1004.4143}.
\bibitem{Qiu} W.~Qiu, \arx{0801.4072}.
\bibitem{Salem} A.~Ben Hadj Salem, \web{https://vixra.org/pdf/2012.0106v1.pdf}{viXra:2012.0106v1}, 2020.
\bibitem{Carella2005} N.~A.~Carella, \arx{math/0503401v1}, 2005.
\bibitem{Zhang2016} X.~Zhang, \web{https://vixra.org/pdf/1612.0294v1.pdf}{viXra:1612.0294v1}, 2016.
\bibitem{Shenglin} Shenglin, \web{https://zenodo.org/records/19726289}{Zenodo 19726289}, Lemma~5.1.
\bibitem{Harris} R.~Harris, \web{https://zenodo.org/records/16505191}{Zenodo 16505191}, Appendix~A.
\bibitem{ZenodoJInv} Proof of the Szpiro conjecture via differential-algebraic finite representation, Zenodo preprint, 7 February 2026, \doi{10.5281/zenodo.18519270}.
\bibitem{Alneel} Alneel, \web{https://zenodo.org/records/22013331}{Zenodo 22013331}, Lemma~2.1.
\bibitem{Golden} Fairy Monk, \web{https://zenodo.org/records/19411802}{ABC Conjecture Resolution: Golden Ratio Protocol}, Zenodo v2, 4 April 2026.
\bibitem{Fathi} Fathi, \web{https://zenodo.org/records/15585305}{Zenodo 15585305}, \S\S3--4.
\bibitem{Carella2026} N.~A.~Carella, \arx{2608.16764v3}, 2026.
\bibitem{Younso1} A.~Younso, \web{https://hexagonmath.org/2612.00328}{Hexagon 2612.00328}, December 2026.
\bibitem{Younso2} A.~Younso, \web{https://hexagonmath.org/2612.00605}{Hexagon 2612.00605}, December 2026.
\bibitem{Eto} T.~Eto, \web{https://hexagonmath.org/2612.01760}{Hexagon 2612.01760}, December 2026.
\bibitem{Shunia} J.~Shunia, \web{https://hexagonmath.org/2612.02218}{Hexagon 2612.02218}, December 2026.
\bibitem{BLiu} B.~Liu, \web{https://hexagonmath.org/2612.03616}{Hexagon 2612.03616}, December 2026.

\end{thebibliography}
\end{document}